\documentclass[11pt,a4paper,twoside]{article}
\usepackage[left=26mm,right=26mm,top=26.5mm,bottom=29mm,headheight=15pt,headsep=18pt,footskip=22pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\newcommand{\titleface}{\sffamily\bfseries}
\usepackage[expansion=false]{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{xcolor,fancyhdr,titlesec,enumitem}
\definecolor{navy}{HTML}{183653}
\definecolor{ink}{HTML}{172432}
\definecolor{teal}{HTML}{006B61}
\definecolor{ruleblue}{HTML}{8299A8}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,bookmarksnumbered,pdfdisplaydoctitle]{hyperref}
\hypersetup{pdftitle={One linkage per level of separation - A proof of the generalized Lehman–Ron conjecture},pdfauthor={Adam Henriksson},pdfsubject={Edge-disjoint linkages between matched levels of the directed Boolean cube},pdfkeywords={Boolean cube, Lehman–Ron, Chakrabarty–Seshadhri, edge-disjoint linkages, directed paths}}
\newcommand{\shorttitle}{One linkage per level of separation}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\sffamily\small\color{teal}\thepage}}
\setlist[enumerate]{leftmargin=2em,itemsep=2pt,topsep=4pt,parsep=0pt}
\titleformat{\section}{\normalfont\Large\sffamily\bfseries\color{navy}}{\thesection.}{.55em}{}
\titleformat{\subsection}[runin]{\normalfont\bfseries\color{navy}}{\thesubsection.}{.5em}{}[.]
\titleformat{\paragraph}[runin]{\normalfont\bfseries\color{navy}}{}{0pt}{}
\titlespacing*{\section}{0pt}{18pt plus 3pt minus 3pt}{9pt plus 2pt minus 1pt}
\titlespacing*{\subsection}{0pt}{12pt plus 2pt minus 1pt}{.5em}
\titlespacing*{\paragraph}{0pt}{6pt plus 2pt minus 1pt}{.45em}
\newtheoremstyle{result}{6pt plus 1pt}{6pt plus 1pt}{\normalfont}{}{\bfseries\color{navy}}{.}{.5em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\KL}{\operatorname{KL}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\rd}{\mathrm d}
\newcommand{\cD}{\mathcal D}
\newcommand{\cS}{\mathcal S}
\newcommand{\cT}{\mathcal T}
\newcommand{\cL}{\mathcal L}
\newcommand{\cP}{\mathcal P}
\newcommand{\cF}{\mathcal F}
\newcommand{\cE}{\mathcal E}
\numberwithin{equation}{section}
\begin{document}
\color{ink}
\thispagestyle{first}
\vspace*{1pt}
{\centering
 {\titleface\color{navy}\fontsize{17.05}{21}\selectfont
 One linkage per level of separation\\
 A proof of the generalized Lehman–Ron conjecture\par}
 \vspace{14pt}
 {\large\color{navy}Adam Henriksson\par}
 \vspace{1pt}
 {\small\sffamily\color{teal}December 29, 2026\par}
}
\vspace{22pt}
\noindent\textcolor{navy}{\textbf{Abstract.}}
Let $\cS$ be a family of $i$-element subsets of $[n]$ and $\cT$ a family
of $(i+r)$-element subsets, where $r\ge1$. Suppose there is a bijection from $\cS$ to $\cT$
taking each set to a superset. Lehman and Ron showed that the two families
can be joined by vertex-disjoint paths, adding one element at a time.
Chakrabarty and Seshadhri found two such linkages with no common edge
when $r\ge2$. We prove their conjecture that there are $r$ pairwise
edge-disjoint linkages. The bound is sharp even for a single pair of sets.
We present a computer-assisted proof, verified in Lean. The results have
not been independently reviewed. The proof below and the formal proof
both reduce the problem to a flow on a cube of dimension $r$. They use
different estimates and numerical certificates.

\section{Introduction}\label{intro}
Write $L_i$ for the family of $i$-element subsets of $[n]=\{1,\ldots,n\}$.
The directed Boolean cube has an edge from $A$ to $A+j=A\cup\{j\}$
for each $j\in[n]\setminus A$. We write $A-j$ for $A\setminus\{j\}$.
A \emph{linkage} between two families $\cS$ and $\cT$ of the same size
consists of $|\cS|$ vertex-disjoint directed paths, one starting at each
member of $\cS$ and one ending at each member of $\cT$.

Lehman and Ron \cite{LR} proved the existence of a linkage under the
hypotheses of Theorem~\ref{main}. Chakrabarty and Seshadhri
\cite[Theorem~2]{CS} obtained two edge-disjoint linkages for $r\ge2$.
The following is their conjectured generalization of the Lehman--Ron
theorem, stated as Conjecture~3 in \cite{CS} and Conjecture~1.3 in
the arXiv version.

\begin{theorem}\label{main}
Let $0\le i<i+r\le n$, $\cS\subseteq L_i$ and $\cT\subseteq L_{i+r}$.
Suppose there is a bijection $\pi:\cS\to\cT$ with $s\subseteq\pi(s)$ for
every $s$. There are $r$ linkages between $\cS$ and $\cT$ whose combined
paths use each edge at most once.
\end{theorem}

The paths from $s$ need not end at $\pi(s)$. In fact, the $r$ linkages
may give different bijections, and paths in different linkages may have
vertices in common. If $\cS=\{s\}$ and $\cT=\{t\}$, the first step adds
one of the $r$ elements of $t\setminus s$. This gives the upper bound $r$
in this example. To attain it, order the $r$ elements cyclically and start
the insertion at each of the $r$ positions. At any given step these paths
add different elements.

For $r\ge3$ we previously obtained the result when $2r\ge n$ or
$\min(i,n-i-r)\le1$ \cite[Theorem~1]{HL}, and in dimensions at most
seven \cite[Theorem~1]{HP}. If two instances satisfy the conjecture,
so does their Cartesian product \cite[Theorem~2]{HP}. The proof below
works for all $n$ and $r$ and does not use these special cases.

\subsection{Flows and linkages}
We use the flow formulation of Chakrabarty and Seshadhri
\cite[Sections~2 and~3]{CS}. Give each vertex capacity one and each
edge capacity $1/r$. We claim that a flow of value $m=|\cS|$ from
$\cS$ to $\cT$ suffices.

Multiply the flow and the capacities by $r$. Splitting each vertex
into an input and an output gives a network with integer capacities.
Starting from zero, the Ford--Fulkerson algorithm \cite{FF} augments
the flow by a positive integer at each step until it reaches the
maximum value $rm$. Every terminal is then saturated. As in \cite[p.~3]{HL}, form a bipartite multigraph,
putting the sources on the left, the targets on the right, and one copy
of each internal vertex on each side. A used cube edge gives an
edge from the left copy of its tail to the right copy of its head.
At an internal vertex $x$ of throughput $d_x$, join its copies by
$r-d_x$ parallel edges. All degrees are now $r$. Repeated application
of Hall's theorem \cite{Hall} gives $r$ perfect matchings. In a matching
the two copies of $x$ are either matched to one another or incident with
one incoming and one outgoing cube edge. The cube edges strictly increase
the level, so they form a linkage. Each cube edge occurs in at most one
matching.

One might try sending one unit from each $s$ to $\pi(s)$, divided
equally among the $r!$ possible orders of insertion. Consider the
example in \cite[p.~3]{HL}. The sources are the three two-element subsets
of $\{1,2,3\}$ and the targets are $\{1,2,3,4,j\}$, $j=5,6,7$. For any
pairing, one of the six orders for each pair uses the edge
$\{1,2,3\}\to\{1,2,3,4\}$. Its load is $3/6$ and its capacity is $1/3$.
The normalization in \cite{HL} multiplies both by three.
We shall distribute the cost of a cut among the terminals and use
these costs to choose the distribution of insertion orders.

\subsection{The flow on one interval}
Fix a set $D$ of $r\ge1$ elements, which we call letters.
A path from $\varnothing$ to $D$ is specified by the order in which the
letters are added. To describe the capacities on this interval we need
the following probabilities. Let $(Y_j)_{j\in D}$ and $Z=(Z_a)_{a\in K}$
be two finite families of mutually independent rate-one exponential
variables. Consider finitely many inequalities
\begin{equation}\label{ineq}
 \prod_{j\in J}Y_j\le b\prod_{a\in I} Z_a,\qquad
 b>0,\quad |I|=|J|\ge1,\quad J\subseteq D .
\end{equation}
Here $I\subseteq K$. The sets $I,J$ and the constant $b$ may vary from one inequality
to the next. The variables with indices in $D$ will be called outside
variables, and the $Z_a$ internal variables. Write $E_A$ for the event that the inequalities
with $J\subseteq A$ hold, and call $u(A)=\Prob(E_A)$ an ownership probability.
It is positive and nonincreasing under inclusion, with $u(\varnothing)=1$.
An empty list of inequalities is permitted.

\begin{proposition}\label{interval}
Let $u,v$ be two ownership probabilities on $D$, possibly given by
different lists of inequalities and different internal variables.
The upward interval
$[\varnothing,D]$ carries a flow of value $\tau=\min\{u(D),v(D)\}$
with vertex and edge capacities
\begin{equation}\label{capacities}
 C(A)=u(A)v(D\setminus A),\qquad C(A,A+i)=u(A)v(D\setminus(A+i))/r .
\end{equation}
\end{proposition}
For a vertex $A$ the two factors refer to the letters already inserted
and the letters still to be inserted. For the edge adding $i$, neither
factor involves $i$ as an outside variable. The two assignments below
explain why this is the capacity that occurs.

\subsection{Two assignments of the cost of a cut}
We first deduce Theorem~\ref{main} from Proposition~\ref{interval}.
For $r=1$ the given matching suffices. Fix $r\ge2$ and suppose that a
flow of value $m$ does not always exist. Choose a counterexample with
$m$ as small as possible. Following \cite[Definition~4 and Lemma~9(i)]{CS},
restrict the network to the union of the intervals between comparable
terminals. By the max-flow min-cut theorem \cite{FF} there is a set of
vertices and edges meeting every path from $\cS$ to $\cT$ and of total
capacity $C<m$. We call the capacity of an item of the cut its cost.
If a terminal belonged to the cut, we could remove it and its mate under
$\pi$. The remaining cut would cost at most $C-1<m-1$, contrary to
minimality.

\paragraph{Assignment to sources.}
A source is eligible for a vertex if it is contained in the vertex.
For an edge we use its tail. We can divide the costs among eligible
sources so that each receives $C/m$. Indeed, for
nonempty $J\subseteq\cS$ the items for which only sources in $J$ are eligible
cost at most $C-(m-|J|)$, since the complementary pairs can route $m-|J|$
units without using these items. Since $C<m$, we have
$C-(m-|J|)\le C|J|/m$. These are precisely the cut conditions for a
fractional assignment with capacity $C/m$ at each source.

Give the ground set independent unit exponentials $Z_j$ and score each source
by $h_s+\sum_{j\in s}\log Z_j$. We next assign the entire cost
of each item to the eligible source with highest score. We can choose the
offsets $h_s$ so that every source receives less than one in expectation.
To see this, write $c_a$ for the cost of item $a$ and $I_a$ for its set
of eligible sources. For $\varepsilon>0$ minimize
\[
 \sum_a c_a\,\E\max_{s\in I_a}
       \left(h_s+\sum_{j\in s}\log Z_j\right)
 -\frac C m\sum_s h_s+\varepsilon\sum_s h_s^2 .
\]
Replacing each maximum by the weighted average given by the fractional
assignment cancels the linear terms in $h$. The remaining logarithms
are integrable, so the first two terms together are bounded below
independently of $h$. Hence a minimizer exists, and comparison with
$h=0$ gives $\varepsilon\|h\|^2=O(1)$. Two distinct sources differ in
some coordinate. Conditioning on the others shows that ties have
probability zero. The difference quotients of each maximum with respect
to an offset are bounded by one, so we may differentiate under the
expectation. At the minimum the expected charge to $s$ is therefore
$C/m-2\varepsilon h_s$. Since $\varepsilon\|h\|=O(\sqrt\varepsilon)$,
all these charges are less than one for sufficiently small $\varepsilon$.

Assign each target to the source of highest score that it contains.
Since the expected numbers of targets assigned to the $m$ sources sum
to $m$, one source $s$ receives at least one target in expectation.
Delete the elements of $s$ from all sets above it and put
\[
  \cF=\{t\setminus s:t\in\cT,\ s\subseteq t\}.
\]
For $A$ contained in a member of $\cF$, let $u(A)$ be the probability
that $s$ wins at $s\cup A$. On any interval $[\varnothing,D]$,
$D\in\cF$, comparison with another source $s'$ gives
\[
 \prod_{j\in s'\setminus s} Z_j\le
 e^{h_s-h_{s'}}\prod_{a\in s\setminus s'} Z_a
 \qquad\text{if }s'\setminus s\subseteq A .
\]
The two products have the same number of factors since $|s|=|s'|$.
Thus $u$ has the form \eqref{ineq}, with the variables indexed by $s$
internal. We have $U=\sum_{D\in\cF}u(D)\ge1$. Restrict the cut to the
union of these intervals. Its cost, with $u(A)$ at $A$ and $u(A)/r$
on every edge leaving $A$, is the expected charge to $s$ and is less
than one.

\paragraph{Assignment to targets.}
Use fresh independent unit exponentials $X_j$ and give each $D\in\cF$
score $g_D-\sum_{j\in D}\log X_j$. We can prescribe the probability of
winning among all targets to be $p_D=u(D)/U$. Indeed minimize the expected
maximum score minus $\sum_D p_D g_D$ on $\sum_D g_D=0$. Up to a constant
the objective is at least $\min_D p_D(\max_Dg_D-\min_Dg_D)$ by testing an
index of largest offset. Thus a minimum exists. The gradient consists of
winning probabilities minus $p_D$. At the constrained minimum its
entries are equal, and since they sum to zero each is zero.

Assign each vertex to the target of highest score that contains it.
For an edge, use the target of highest score that contains its \emph{head}.
For a fixed target $D$, let
$v(B)$ be its winning probability among targets containing $D\setminus B$.
A competitor $F\ne D$ requires the comparison
\[
 \prod_{j\in D\setminus F}X_j\le
   e^{g_D-g_F}\prod_{j\in F\setminus D}X_j
\]
exactly when $D\setminus F\subseteq B$. Thus $v$ also has form \eqref{ineq}
and $v(D)=p_D\le u(D)$. A vertex $A\subseteq D$ of the restricted cut
contributes $u(A)v(D\setminus A)$ to the expected charge to $D$. An
edge from $A$ to $A+i\subseteq D$ contributes
$u(A)v(D\setminus(A+i))/r$, since the first assignment uses the tail
and the second uses the head. These are the capacities in
\eqref{capacities}. On this interval the cut separates $\varnothing$
from $D$. By Proposition~\ref{interval} its cost in these capacities is
at least $p_D$. Summing over $D$ gives a total cost of at least one,
a contradiction.

It remains to prove Proposition~\ref{interval}. In Section~\ref{clocks}
we change the distribution of the order of insertion to reduce the
load on certain vertices and edges. Sections~\ref{entropy} and~\ref{cap}
give bounds for the capacities. In Section~\ref{payments} we compare
the two bounds. The estimates for $r\ge500$ are given in
Section~\ref{large}. Sections~\ref{sets} and~\ref{computations} give the
additional inequalities for smaller $r$ and the finite calculations.

\section{Choosing the order of insertion}\label{clocks}

A permutation of $D$ gives a path whose vertices are the sets of its
first $q$ letters, $0\le q\le r$. A distribution on permutations thus
gives a unit flow. The load on a vertex or edge is the probability that
the path uses it. Write $p_0$ for this probability under the uniform
distribution. For a vertex $A$ and an edge $(A,A+i)$, with $q=|A|$,
the values of $p_0$ are $\binom rq^{-1}$ and $1/(r\binom{r-1}q)$,
respectively. Write $L(A)$ and $L(A,A+i)$ for the \emph{normalized loads}
obtained by dividing each load by its $p_0$. We call
$\log(C/(\tau p_0))$ the \emph{log capacity}, with $C$ as
in \eqref{capacities}. If the logarithm of each normalized load is at most
the corresponding log capacity, multiplying the flow by $\tau$ proves
Proposition~\ref{interval}. For a list $z$ put $z_A=\sum_{i\in A}z_i$.

\subsection{Biased transpositions}
Moving a letter earlier in the permutation can increase its probability
of belonging to the first $q$ letters. For a vertex we need the probability
that these letters form a given set. For an edge we also need to specify
the next letter, which we call the \emph{pivot}.

Partition $D=P\sqcup N$. For $i\in P$, $j\in N$ choose rates $x_{ij}\ge0$,
extended by zero elsewhere. Put $a_i=\sum_j x_{ij}$, $b_j=\sum_i x_{ij}$,
and $h_i=a_i-b_i$. Start with a uniform permutation. Give the pairs $(i,j)$
independent Poisson clocks of rates $x_{ij}$. When a clock rings, interchange
$i$ and $j$ if $j$ precedes $i$. Put
\[
 F_t(b)=\int_0^t e^{-bu}\,\rd u,\qquad
 u_j(A)=\sum_{p\in A} x_{pj}.
\]
\begin{lemma}\label{clock}
At each time $t\ge0$ the normalized vertex load at $A$ is at most $\exp(t h_A)$.
The normalized load at an edge adding $i$ there is at most
$\exp(t h_A) B_i(A,t)$, where
\[
 B_i(A,t)=
 \begin{cases}
  1+\displaystyle\sum_{j\in N\setminus A}x_{ij}F_t(b_j),&i\in P,\\
  e^{-t b_i}(1+t u_i(A)),&i\in N .
 \end{cases}
\]
In particular $B_i(A,1)\le\exp((h_i)_+)$, and $B_i(A,1)\le1$ at the last edge.
\end{lemma}

\begin{proof}
Fix $q$. The event that the first $q$ letters form $A$, followed by $i$,
specifies three ordered blocks with free internal order. Swaps within
a block preserve the event. An inverted pair in different blocks gives a
loss, and a correctly ordered pair in different blocks gives an incoming
term from the state obtained by interchanging the two letters. All
states have the same uniform probability, so the normalized probabilities
satisfy the forward equation
with these transition rates. A differentiable supersolution with initial
values one bounds them above, since a matrix with nonnegative off-diagonal
entries has an entrywise nonnegative exponential for positive time.

First consider the two blocks $A$ and $D\setminus A$. Let $L_0$ be the sum of rates
from $P\setminus A$ to $N\cap A$, and $I$ the sum from $P\cap A$ to
$N\setminus A$. Then $I-L_0=h_A$. In an incoming term from $A-p+j$ with
$p\in P$, $j\in N$, the ratio of the proposed bound to $\exp(t h_A)$ is
$e^{-t(a_p+b_j)}\le1$. This proves the vertex bound.

For three blocks we check both pivot types simultaneously, always dividing
by $\exp(t h_A)$. When $i\in N$, the loss is $L_0+b_i-u_i(A)$.
Incoming swaps retaining the pivot have total rate $I-u_i(A)$ and each
preceding bound in these units is at most $B_i(A,t)$, since removing $p$
cannot increase $u_i$. A swap coming from pivot $p\in A\cap P$ and prefix
$A-p+i$ contributes at most
\[
 x_{pi}e^{-t(a_p+b_i)}(1+t a_p)\le x_{pi}e^{-t b_i}.
\]
Summing over $p$ gives at most $u_i(A)e^{-t b_i}$. In all we obtain
$h_A B_i+\partial_t B_i$ after including the loss.

When $i\in P$, the loss is $L_0$. An incoming swap retaining the pivot,
from $A-p+j$, contributes at most
$x_{pj}(B_i(A,t)-x_{ij}F_t(b_j))$, after dropping
$e^{-t(a_p+b_j)}$. Relative to $I B_i$ the saving for $j$ is at least
$u_j(A)x_{ij}F_t(b_j)$. The incoming term from pivot $j$ is at most
$x_{ij}e^{-t b_j}(1+t u_j(A))$. Since $F_t(b_j)\ge t e^{-t b_j}$,
the saving covers the second term. The first terms sum to $\partial_t B_i$.
This proves the supersolution inequalities. The final claims use
$F_1(b)\le1$, $u_i(A)\le b_i$, and the empty sum when $i\in P$ is last.
\end{proof}

\subsection{A subset condition}
We now choose the rates in Lemma~\ref{clock}. Our aim is to bound
the load on a prefix $A$ by prescribing a lower bound $\cD(B)$ on a
sum over the remaining letters $B=D\setminus A$. We call $\cD(B)$ the
price of $B$. The upper bound on this price in \eqref{budget} below is
the budget. Section~\ref{entropy} will give the nonnegative lists $d_i,e_i$ with
$\beta_i=d_i-e_i$ and $T=\beta_D\ge0$. A set function is supermodular if
its value on a union plus its value on the intersection is at least the sum
of the two values. The reverse inequality defines submodularity.
Put $k=|B|$ and $q=r-k$. Choose numbers $c_i\ge e_i$,
put $x_i=\exp c_i-1$ and $U_B=\sum_{i\in B}x_i$.

\begin{lemma}\label{prices}
Suppose $\cD$ is nondecreasing and supermodular,
$\cD(\varnothing)=0$, $\cD(D)=T$. Assume for every nonempty proper $B$
with $U_B<q$ that
\begin{equation}\label{budget}
  \cD(B)\le -q\log(1-U_B/q)-e_B+d_B .
\end{equation}
Then there are a permutation law and numbers $y_i\ge0$ with $y_D=T$,
$y_B\ge\cD(B)$ for every $B$, for which the logarithms of normalized
vertex and edge loads satisfy
\begin{align}
  \log L(A)&\le y_A-\beta_A,\label{vload}\\
  \log L(A,A+i)&\le y_A-\beta_A+
       \min\{c_i,(y_i-\beta_i)_+\}.\label{eload}
\end{align}
The minimum in \eqref{eload} may be replaced by zero for $k=1$.
\end{lemma}
\begin{proof}
Put $M(A)=T-\cD(D\setminus A)$. This is nondecreasing and submodular with
$M(\varnothing)=0$ and $M(D)=T$. Choose $N$ maximizing
$W=\beta_N-M(N)\ge0$. If $W=0$, take $y=\beta$ and uniform chains.
Indeed $y_B\ge\cD(B)$ by complementation, giving nonnegativity on singletons.
Otherwise $1\le n_0=|N|<r$. Set $P=D\setminus N$.

We use the following form of the polymatroid allocation rule
of Edmonds \cite{Edmonds}. We include the argument since the function
below need not be nondecreasing. Let $J$ be a finite ground set.
For nonnegative submodular $g$ with $g(\varnothing)=0$ and nonnegative
caps $l_i$, the maximum of $z_J$ subject to $0\le z_i\le l_i$ and
$z_A\le g(A)$ for every $A\subseteq J$ is
$\min_A(g(A)+l_{J\setminus A})$. At a maximum every uncapped coordinate
belongs to a tight set ($z_A=g(A)$), and unions of tight sets are tight by submodularity.
For their union $A$ we have $z_A=g(A)$ and $z_i=l_i$ off $A$,
giving equality. If every coordinate is capped, take $A=\varnothing$.

On $N$ take $g=M$ and $l_i=\beta_i$, which are nonnegative there by
maximality of $W$ and monotonicity of $M$. The minimum is $M(N)$ by
maximality. With $b_i=\beta_i-z_i$ we have $b_N=W$ and
$\beta_A-b_A\le M(A)$ for $A\subseteq N$. On $P$ take
\[
 g(A)=M(N\cup A)-M(N)-\beta_A,\qquad
 l_i=\frac{W x_i}{n_0(1-e^{-W/n_0})}.
\]
Now $g$ is nonnegative by maximality, submodular, and $g(P)=W$.
For $B=P\setminus A$, put $W_B=W-g(A)=\cD(B)-\beta_B$.
If $W_B>0$, then $B$ is nonempty and \eqref{budget} implies
$U_B\ge q(1-e^{-W_B/q})$, also true when $U_B\ge q$.
The right side increases with $q$ and its ratio to $W_B$ decreases with
$W_B$. Since $q\ge n_0$ and $W_B\le W$, we get $l_B\ge W_B$.
Thus we can choose $0\le a_i\le l_i$ of total $W$ with $a_A\le g(A)$.

Extend $a,b$ by zero. Then $y=\beta+a-b$ satisfies $y_D=T$ and
$y_A\le M(A)$ for all $A$. Indeed apply the two allocation bounds to
$A\cap N$ and $A\cap P$ and use
$M(A\cap N)+M(A\cup N)\le M(A)+M(N)$. Complementation gives $y_B\ge\cD(B)$.
Use rates $x_{ij}=a_i b_j/W$ in Lemma~\ref{clock}. At time one the
additional factor for $i\in P$ is at most
\[
 1+\frac{a_i}{W}\sum_{j\in N}(1-e^{-b_j})
 \le 1+\frac{a_i}{W}n_0(1-e^{-W/n_0})\le e^{c_i}.
\]
For $i\in N$ it is at most one. This gives all the assertions.
\end{proof}

The budget on the right of \eqref{budget} is nonnegative, since
$-q\log(1-U_B/q)\ge U_B\ge e_B$. It is nondecreasing under inclusion
where finite. Indeed decreasing $q$ increases the first term, and adding $i$
increases that term by at least $x_i\ge e_i$. We give the budget value
$+\infty$ when $U_B\ge q$ and $B$ is proper and nonempty. For $1\le k<r$ put
\begin{equation}\label{penalty}
 \cP_k(U)=-q\log(1-U/q)-k\log(1+U/k),\qquad 0\le U<q.
\end{equation}
It is nonnegative, increasing and convex. By Jensen's inequality the
budget is at least $\cP_k(U_B)+d_B+\sum_{i\in B}(c_i-e_i)$.

\section{Entropy of the ownership probabilities}\label{entropy}
We next estimate how much the ownership probability can increase
when some of the inequalities in \eqref{ineq} are left out.
We give the argument for $v$, writing $E_A$ for its defining event.
All logarithms are natural.
Let $P_0$ be the original product law, $Q=P_0(\,\cdot\mid E_D)$,
and $t=\KL(Q_Z\Vert P_{0,Z})$, the relative entropy on the internal
variables. In a given order of the outside letters form the increments
\[
 e_i^{\rm ord}=\E_Q\,\KL(Q_{Y_i\mid Z,Y_{<i}}\Vert P_{0,Y_i}).
\]
Here $Y_{<i}$ is the vector of variables preceding $Y_i$ in that order.
Conditioning on $E_D$ gives $\KL(Q\Vert P_0)=-\log v(D)$. By the
chain rule for relative entropy, the increments sum to $-\log v(D)-t$
in every order. Average each increment over all $r!$ orders. Since
$\tau\le v(D)$, we may increase the averages by nonnegative amounts
summing to $\log(v(D)/\tau)$. Denote the resulting numbers by $e_i$.
Use the same convention for $u$, with $s,d_i$ in place of $t,e_i$.
Reversing the interval and exchanging $u,v$ if needed, we have
\begin{equation}\label{data}
 0\le s\le t,\qquad s+d_D=t+e_D=-\log\tau,\qquad
 \beta_i=d_i-e_i,\quad T=\beta_D=t-s .
\end{equation}
All increments are finite, since the total divergence for conditioning on
an event of positive probability is finite. Write $\mu_i=\E_Q Y_i$ for $v$ and
denote the corresponding means for $u$ by $\nu_i$.

\subsection{Single letters}
Define, with the continuous value $\varphi(0)=0$,
\[
 \begin{aligned}
 f(a)&=a-1-\log a, & \varphi(x)&=x\log(1+1/x),\\
 h(p)&=\log(1+\varphi^{-1}(p)), &
 f_r(a)&=\frac{(r-1)f(a)+h(1-a)}{r}.
 \end{aligned}
\]
The ranges used are $0<a\le1$, $x\ge0$, $0\le p<1$.
The function $\varphi$ is increasing and concave with limit one.
So is $c\mapsto\varphi(e^c-1)$, by differentiation. Hence $h$ is convex
and $f_r$ is decreasing and convex. Set $p_i=1-\mu_i$ and
$\ell_i=\log(v(D-i)/\tau)$, the actual log capacity of the first edge $i$.
\begin{lemma}\label{letters}
We have
\[
 0<\mu_i\le1,\qquad
 h(p_i)\le\ell_i,\qquad e_i\ge f_r(\mu_i)\ge f(\mu_i),\qquad
 d_i\ge f_r(\nu_i).
\]
\end{lemma}
\begin{proof}
Given all other variables, $Y_i$ under $Q$ is a unit exponential restricted
to an initial interval of mass $M\in(0,1]$. Its conditional mean is
$1-\varphi(1/M-1)$ and its divergence from the original law is $-\log M$.
Undoing the conditioning gives $\E_Q(1/M)\le v(D-i)/v(D)$. Concavity
of $\varphi$ proves the assertion about $\ell_i$.
By convexity of relative entropy each increment dominates the marginal
divergence, which is at least $f(\mu_i)$ by subtracting the divergence from
the exponential law of mean $\mu_i$. The same comparison for a single
truncated exponential gives $h(1-a)\ge f(a)$. In the fraction $1/r$ of orders
where $i$ is last, Jensen gives $\E_Q(-\log M)\ge h(p_i)$. This proves the
averaged bound, and the argument for $u$ is identical.
\end{proof}

\subsection{Exponential dilation and projection}
For a measurable increasing set $H$ in the positive orthant and
product unit exponential law $\sigma$, we have
\begin{equation}\label{dilation}
  \sigma(cH)\le \sigma(H)^c\qquad (c\ge1).
\end{equation}
The case $c=1$ is immediate. For $c>1$ there is equality in one
dimension. Let $b(x)$ be the measure of
the section at first coordinate $-\log x$, decreasing on $(0,1)$.
Induction on dimension and substitution give
\[
 \sigma(cH)\le\int_0^1 c x^{c-1}b(x)^c\,\rd x
 \le\int_0^1 c\left(\int_0^x b(y)\,\rd y\right)^{c-1}b(x)\,\rd x
 =\sigma(H)^c .
\]

For real $m>0$ put $G_m=\Gamma(m+1)^{1/m}$. It increases by the moment
inequality for one exponential variable. For $l\ge1$ put
\[
 \cL_l(t,y)=\inf_{m\ge l}
 \left\{l\left(\log G_m+\frac t m\right)
              -(1-G_l/G_m)y\right\},\qquad \cL_0(t,0)=0 .
\]
\begin{lemma}\label{projection}
If $|B|=l$, then
\begin{equation}\label{proj}
 -\log v(B)\le e_B+\cL_l(t,\mu_B)-\log(l!).
\end{equation}
The corresponding bound for $u$ uses $s,d,\nu$.
\end{lemma}
\begin{proof}
For $B=\varnothing$ both sides vanish. Take $l\ge1$, $m\ge l$,
$p=m/l$ and $c=G_l/G_m$. Define
\[
 W(Z)=\E_{P_0}\!\left[\ind_{E_B}
             \exp\left((1-c)\sum_{j\in B}Y_j\right)\,\middle|\,Z\right].
\]
We prove $\|W\|_{L^p(P_0)}\le c^{-l}v(B)$.

Let $\mathcal I_B$ consist of the triples $(I,J,b)$ in \eqref{ineq}
with $J\subseteq B$. If $\mathcal I_B$ is empty then $W=c^{-l}$ and
$v(B)=1$, so the bound holds with equality. Otherwise write
$Y_j=R\omega_j$ for $j\in B$, where $R=\sum_{j\in B}Y_j$.
Under $P_0$, $R$ has the gamma law of shape $l$ and rate one and is
independent of the uniform direction $\omega$ on the simplex. Almost
surely all $\omega_j$ are positive. For fixed $\omega$, the event $E_B$
is given by $R\le U$, where
\[
 U=U_\omega(Z)=\min_{(I,J,b)\in\mathcal I_B}
 \left(\frac{b\prod_{a\in I}Z_a}{\prod_{j\in J}\omega_j}\right)^{1/|J|}.
\]
Thus $U$ is positive and finite almost surely, nondecreasing in each
coordinate of $Z$ and homogeneous of degree one. Write $H_l$ for the
distribution function of $R$. Given $Z$ and $\omega$, the probability
of $E_B$ is $H_l(U)$ and the tilted integral is $c^{-l}H_l(cU)$.

Still fixing $\omega$, choose $a=a(\omega)>0$ so that
$\E H_l(aX)=\E_Z H_l(U)$ for a unit exponential $X$. This is possible
since $\E H_l(aX)=(a/(1+a))^l$. By \eqref{dilation},
$\Prob(U>\rho x)\le\Prob(U>x)^\rho$ for $\rho\ge1$.
Thus $-\log\Prob(U>x)/x$ is nondecreasing in $x>0$. The corresponding
ratio for $aX$ is the constant $1/a$. Hence the survival function of $U$
first lies above that of $aX$ and then below it, allowing equality.
The same is true after applying $H_l$. Since the transformed means
agree, integration from $z$ to one gives
\[
 \E(H_l(U)-z)_+\le \E(H_l(aX)-z)_+ .
\]
For $z$ before the crossing this follows by subtracting the integrals
up to $z$ from the equal means. For $z$ after the crossing it follows
directly. This is the single-crossing argument of Ohlin \cite{Ohlin}.
By piecewise linear approximation the same comparison holds for the
expectations of every continuous convex function on $[0,1]$.
The map $z\mapsto H_l(cH_l^{-1}(z))$ has derivative
$c^l\exp((1-c)H_l^{-1}(z))$, so the map and its $p$th power are increasing and convex, with
continuous extensions at zero and one.
It therefore suffices to show
\begin{equation}\label{tilt}
 \E H_l(caX)^p\le (a/(1+a))^m .
\end{equation}
In this formula $c=G_l/G_m\le1$.

Let $V$ have density $l v^{l-1}$ on $(0,1)$. Write
$H_l(x)=x^l\E e^{-xV}/l!$, $h_0=1/a$ and $w=1/(1+h_0)$.
Integrating by parts and making the substitution $x=cwz$ in
$(1+h_0)^m\int_0^\infty e^{-h_0x/c}\,\rd(H_l(x)^p)$ gives
\[
 (1+h_0)^m\E H_l(caX)^p
 =\frac{p c^m}{(l-1)!(l!)^{p-1}}
   \int_0^\infty z^{m-1} e^{-z(1-w+cw)}
                 (\E e^{-cwzV})^{p-1}\,\rd z.
\]
The right side is log-convex in $w$ by H\"older, first for the Laplace
transform and then the integral. At $w=1$ the integral with its prefactor
equals one by integration against $\rd(H_l^p)$. At $w=0$ it equals
$c^m\Gamma(m+1)/(l!)^p=1$. This proves \eqref{tilt}. The convex
comparison above gives $\|H_l(cU)\|_{L^p(Z)}\le\E_Z H_l(U)$ for each
fixed direction. Minkowski's inequality now gives
\[
 \|W\|_{L^p(P_0)}\le c^{-l}\E_\omega\|H_l(cU_\omega(Z))\|_{L^p(Z)}
 \le c^{-l}\E_\omega\E_Z H_l(U_\omega(Z))=c^{-l}v(B).
\]

Finally, in each conditional entropy increment for $i\in B$ retain
only $Z$ and those earlier variables indexed by $B$. By convexity
this cannot increase the expected increment. Thus the mean relative
entropy of $(Y_j)_{j\in B}$ given $Z$ is at most $e_B$.
Given $Z$, compare the conditional law of this vector under $Q$ with
the law of density $\ind_{E_B}\exp((1-c)\sum_{j\in B}Y_j)/W(Z)$ relative
to its original product law. Nonnegativity of the relative entropy and
the fact that $Q$ is supported on $E_B$ give the first inequality in
\[
 -e_B+(1-c)\mu_B\le\E_Q\log W
 \le\frac{t+\log\E_{P_0}W^p}{p}.
\]
The last step is Jensen applied under $Q_Z$ to $W^p/(\rd Q_Z/\rd P_{0,Z})$.
Substitution and $l\log G_l=\log(l!)$ give \eqref{proj}.
\end{proof}

For $z\ge0$ define $L_z\ge0$ by $\sum_{j=1}^r (L_z-\log j)_+=z$. Set
\[
 \alpha_j=\max(L_s,\log j),\quad
 \gamma_j=\max(L_t,\log j),\quad
 \lambda=e^{L_t},\quad \delta=\gamma_r-\log r .
\]
The untilted bound for $1\le l\le r$ is given by
\begin{equation}\label{water}
 L_t=\min_{1\le m\le r}\frac{t+\log(m!)}m,\qquad
 \cL_l(t,\mu_B)\le\sum_{j=1}^l\gamma_j
 =\min_{l\le m\le r} l\,\frac{t+\log(m!)}m .
\end{equation}
Here the minima are over integers. The first holds
because the sum of all positive parts dominates the sum of any first
$m$ terms, with equality at the last index with $\log j\le L_t$.
For the second, take the larger of that index and $l$. If $l$ is larger,
the sequence $(t+\log(m!))/m$ is nondecreasing from $l$ onwards.
In particular $\sum_{j=1}^l\gamma_j$ is concave in $t$.

\section{A scalar bound for the sum of the means}\label{cap}
To bound $\mu_D$ in terms of $t$, apply the proof of
Lemma~\ref{projection} to $B=D$ before increasing the average increments
in Section~\ref{entropy}. Their sum at that stage is $-\log v(D)-t$.
For every $m\ge r$ this gives
\[
 t+\log(r!)\le r\log G_m+rt/m-(1-G_r/G_m)\mu_D .
\]
Equality holds at $m=r$, so the derivative from the right with respect
to $m$ is nonnegative there. With $\psi=(\log\Gamma)'$ and
$t_*=r\psi(r+1)-\log(r!)$ we have $(\log G_m)'|_{m=r}=t_*/r^2$. Thus
\begin{equation}\label{fulltilt}
 t\le t_*\left(1-\frac{\mu_D}{r}\right).
\end{equation}
This is the bound used in the formal proof. For the finite calculations
below we use a family of densities depending on one parameter.

Let $X$ have the unit exponential law $\sigma_1$ and put
$F(Z)=P_0(E_D\mid Z)$. Rearrange $F(Z)/v(D)$ in increasing order on
the exponential probability space. More precisely, for $x>0$ put
\[
 g(x)=\inf\{u\ge0:\Prob_{P_0}(F(Z)/v(D)>u)\le e^{-x}\}.
\]
Then $g$ is nondecreasing and $g(X)$ has the same distribution as
$F(Z)/v(D)$ under $P_0$. Since the latter is the density of $Q_Z$
relative to $P_{0,Z}$, we have $\int g\,\rd\sigma_1=1$ and
$t=\int g\log g\,\rd\sigma_1$. Put $m_0=\int xg(x)\,\rd\sigma_1(x)-1$.
We claim that
\begin{equation}\label{firstmean}
 t\le m_0\le \sum_{j\in D}p_j=r-\mu_D .
\end{equation}
For the first inequality, the density $g(x)e^{-x}$ relative to Lebesgue
measure is at most its survival function, since $g$ is nondecreasing.
If $Y$ has this density and $S$ denotes its survival function,
$S(Y)$ is uniform on $(0,1)$. Consequently
$1+m_0-t=\E[-\log(g(Y)e^{-Y})]\ge\E[-\log S(Y)]=1$.
For the second, \eqref{dilation} gives
$\Prob(Z\in H/c)\ge\Prob(Z\in H)^{1/c}$ for $c\ge1$ and increasing $H$.
Integration over level sets gives
$\E g(cX)\le \E F(cZ)/v(D)$, with equality at one. Differentiate on the
right at one. In the first integral change variables, obtaining $m_0$.
In the second, scale all $r$ outside exponentials, obtaining $r-\mu_D$.
The differentiations are justified by exponential domination near one,
since $g$ is bounded and the event indicator is bounded.

For $b>0$ define the density and functions
\[
 g_b(x)=\frac{\min(x,b)^r}{r!\,H_r(b)},\qquad
 H(b)=\frac{b^r e^{-b}}{(r-1)!\,H_r(b)},\qquad
 t(b)=\int g_b\log g_b\,\rd\sigma_1,
\]
where $H_r$ is the gamma distribution function of shape $r$.
Use limits at zero and infinity.
\begin{lemma}\label{scalarcap}
$t(b)$ increases continuously from zero to
$t_*$ in \eqref{fulltilt}. The function $H$ decreases continuously from $r$ to zero.
There is a $b\in[0,\infty]$ with
\begin{equation}\label{band}
       t=t(b),\qquad \mu_D\le H(b).
\end{equation}
The same statement holds for $s,\nu_D$.
\end{lemma}
\begin{proof}
The density $g_b$ is normalized by integration by parts. The law
$g_b\,\rd\sigma_1$ is that of $V_b+E$, where $V_b$ is a gamma variable $V$
of shape $r$ and rate one conditioned on $V\le b$, and $E$ is an independent
unit exponential. This follows by convolution. Integration gives
$\E V_b=r-H(b)$, strictly increasing in $b$, and
$H'(b)=-H(b)(b+H(b)-r)/b$. The densities $g_b$ increase in likelihood
ratio order with $b$. Thus their entropy increases, by the tangent
inequality for $x\log x$ at the smaller-parameter density and monotonicity
of its logarithm. The endpoint densities are $1$ and $x^r/r!$.
Integration gives the stated endpoints of $t(b)$ and dominated convergence
gives continuity.

If there are no constraints, then $g=1$ and $b=0$ suffices.
Otherwise, along each strictly positive ray $F$ increases continuously
from zero to one. Indeed, the radial representation in the proof of
Lemma~\ref{projection} gives an average of gamma distribution functions
evaluated at positive multiples of the distance along the ray. It follows
that $F(Z)$ has no atoms or gaps in $(0,1)$. In particular
$\Prob_{P_0}(F(Z)/v(D)>g(x))=e^{-x}$ for $x>0$.

We need two properties of this rearrangement. First, scaling the
outside letters gives $F(cz)\le c^r F(z)$ for $c\ge1$. Consequently
$\{F>c^r u\}\subseteq c\{F>u\}$ and \eqref{dilation} implies
$g(cx)\le c^r g(x)$. In particular $g(x)\ge x^r g(1)$ for $0<x\le1$,
so the logarithm in the comparison below is integrable near zero.
Second, $\log g$ is concave. In logarithmic coordinates
the inequalities \eqref{ineq} are affine while every exponential variable
has log-coordinate density $\exp(x-e^x)$. Pr\'ekopa's marginal theorem
\cite[Theorem~6]{Prekopa} implies log-concavity of $F(\exp z)$ in $z$.
For fixed $u$, integrate the density of $\log Z$ over the set of $z$
such that $\log(F(\exp z)/v(D))\ge u$. The set of pairs $(z,u)$ satisfying
this inequality is convex. A second application of Pr\'ekopa's theorem
shows that the resulting survival function of $\log(F(Z)/v(D))$ is
log-concave in $u$. Its negative logarithm is increasing and convex,
with inverse $\log g$.

If $m_0=0$, then $t=0$ by \eqref{firstmean} and we take $b=0$.
Otherwise $0<m_0<r$ since $\mu_D>0$. Choose $b_0$ with $H(b_0)=r-m_0$.
The densities $g$ and $g_{b_0}$ have equal mass and mean. Their difference
has successive signs $+,-,+$, since $g(x)/x^r$ decreases and $g(x)$
increases. Unless they agree, equality of mass and first moment requires
two crossings. Subtract the affine function through the values of $\log g$
at those crossings. Concavity gives
$\int (g-g_{b_0})\log g\,\rd\sigma_1\le0$. The tangent inequality at $g$
for $x\log x$ now gives $t\le t(b_0)$. Choose $b\le b_0$ with $t(b)=t$.
Then $H(b)\ge H(b_0)=r-m_0\ge\mu_D$, as desired.
\end{proof}

For the finite checks set $v_0=1$ and $v_j=v_{j-1}b/(r+j)$ for $j>0$.
Then
\begin{align}
 V(b)&=\sum_{j\ge0}v_j,\qquad
 W(b)=\sum_{j\ge0}v_j\sum_{i=1}^j\frac1{r+i},\notag\\
 t(b)&= b-\log V(b)-r W(b)/V(b),\qquad H(b)=r/V(b).\label{series}
\end{align}
In fact the integral of $\min(x,b)^r$ against $\sigma_1$ equals
$e^{-b}b^r V(b)$ by integration by parts and the incomplete gamma series.
For positive real $r$ the series is locally differentiable term by term.
Differentiating the logarithm in $r$ gives the expectation of
$\log\min(X,b)$ under the capped law, proving \eqref{series}.
Beyond an index $j$ with $2b<r+j$, the tails of $V,W$ are bounded by
$v_j$ and $v_j(\sum_{i=1}^j 1/(r+i)+2/(r+j))$ by geometric summation.

\section{Paying for vertices and edges}\label{payments}
Assume $r\ge2$. For a fixed prefix $A$, Lemma~\ref{prices} gives an upper bound on
the logarithm of its normalized load in terms of $y_A=T-y_B$.
A lower bound on $y_B$ will therefore suffice. We first choose this
lower bound using only the number of letters left to insert. For $1\le k\le r$ define
\[
 A_k^*=\sum_{j=r-k+1}^r\alpha_j,\quad
 d^0_k=\gamma_r+\sum_{j=1}^{k-1}\gamma_j-A_k^*,\qquad d^0_0=0.
\]
Thus $d^0_r=T$, $d^0_1=\gamma_r-\alpha_r\le\delta$, and for $q=r-k$,
\begin{equation}\label{R}
 R_q=T-d^0_k=\sum_{j=1}^q(\gamma_{r-j}-\alpha_j).
\end{equation}
For $A\subseteq D$ of size $q$ and $B=D\setminus A$ of size $k\ge1$,
cancelling factorials in \eqref{proj}--\eqref{water} gives the lower bounds
\begin{align}
 \log\!\left(\binom rq C(A)/\tau\right)
   &\ge R_q-\beta_A+\gamma_r-\gamma_k,\label{vraw}\\
 \log\!\left(r\binom{r-1}q C(A,A+i)/\tau\right)
   &\ge R_q-\beta_A+e_i+\delta.\label{eraw}
\end{align}
In particular $\ell_i\ge e_i+\delta$. The two endpoint vertex capacities
are adequate by definition of $\tau$.

\subsection{Rank prices}
First take $c_i=e_i+\delta$ and $\cD(B)=\max(0,d^0_k)$.
This is nondecreasing and supermodular. In fact $d^0_{k+1}-d^0_k
=\gamma_k-\alpha_{r-k}$ for $k\ge1$, increasing with $k$.
If $\delta=0$, $d^0_1=0$ and taking the positive part gives convexity
from zero. Otherwise the $\gamma_j$ are constant and $d^0_2\ge2d^0_1$.
Convexity of the cardinality function gives supermodularity. If
\eqref{budget} holds, the bounds \eqref{vraw}--\eqref{eraw} dominate
the load estimates by $y_A=T-y_B\le T-\cD(B)$, proving the interval assertion.
The budget holds for $k=1$ since $c_i=e_i+\delta$. For $2\le k<r$
a sufficient test is
\begin{equation}\label{rawtest}
  d^0_k-k\delta\le\cP_k(U_B)+d_B
   \quad\text{whenever } U_B<q .
\end{equation}
For a test depending only on $t$ one may replace the left side by
\begin{equation}\label{Dz}
 D_q-k\delta,\qquad
 D_q=\delta+\sum_{j=1}^{k-1}\big(\gamma_j-\log(q+j)\big).
\end{equation}
Here $D_q\ge d^0_k$ since $\alpha_j\ge\log j$. When $\delta>0$ all the
$\gamma_j$ are equal to $L_t$. In both cases we have
\[
 D_q-k\delta=\sum_{j=1}^{k-1}
       \big(\min(\gamma_j,\log r)-\log(q+j)\big).
\]
If $a=\min(1,H(b)/k)$ with $b$ as in \eqref{band}, then
$U_B\ge k(\exp f(a)-1)$ by Lemma~\ref{letters} and Jensen.
We may use this lower bound in \eqref{rawtest} and discard $d_B$.

\subsection{Charging more at the first edge}
The bound for the first edge may have some slack. Increasing $c_i$
up to its actual log capacity $\ell_i$ increases the budget in
\eqref{budget}, but also increases the load bound for an interior edge
adding $i$. We first estimate how much can be gained at the first edge.
For $0\le p<1$ we have
\begin{equation}\label{phiineq}
 h(p)-f(1-p)\le (1-\log2)p\le 0.31p .
\end{equation}
To see this put $p=\varphi(x)$, $y=1/(1+x)$,
$z=(1-p)/y=\sum_{n\ge1}y^{n-1}/(n(n+1))$.
We need $\log z+(\log 2)(1-yz)\le0$, an expression vanishing at both
endpoints. Multiply its derivative by $z$. The ratio of the coefficients
of $y^{n-1}$ in $z'$ and $z(z+yz')$ is
\[
 \frac{n(n+3)}{(n+1)(n+2\sum_{j=1}^n1/j)}
\]
by partial fractions. It is below $0.69$ for $1\le n\le4$ and exceeds
$0.694$ for $n\ge5$, by bounding the harmonic sum by
$\sum_{j=1}^5 1/j+(n-5)/6$ and expanding in $n-5$.
Since $0.69<\log2<0.694$, the derivative times $z$ has negative coefficients
through degree three and positive ones thereafter. Division by $y^3$ shows
that the sign changes at most once, from negative to positive. This proves
\eqref{phiineq}.

For each column of the following table, put $x=\exp(f(a)+w)-1$.
For $0<a\le1$ we have
\begin{equation}\label{caps}
 1-a\le \varphi(x)+v x,\qquad
 \begin{array}{c|ccccc}
 w&0.08&0.10&0.12&0.15&0.18\\
 v&0.170&0.100&0.060&0.028&0.012
 \end{array}
\end{equation}
The finite verification of \eqref{caps} is specified in
Section~\ref{computations}. All decimal constants in inequalities are exact
rationals. In particular with $w=0.15$ one can use the looser $v=0.15$.

Suppose $\log\lambda+w\le\log(r-1)$, with $w=0.15$ or $0.31$.
Take $c_i=\min(e_i+w,\ell_i)$. For $w=0.15$ we have
$p_i\le\varphi(x_i)+0.15x_i$ by \eqref{caps} and Lemma~\ref{letters}.
For $w=0.31$ we have $p_i\le\varphi(x_i)$ by \eqref{phiineq}.
Write $X_v(a)$ for the unique nonnegative $x$ solving
$\varphi(x)+vx=1-a$ for $0<a\le1$. This decreasing convex function gives
$U_B\ge k X_v(\min(1,H(b)/k))$, with $v=0.15$ or $0$, respectively.

For $2\le k<r$ set
\begin{equation}\label{repair}
 \cD_k=\max\left(0,\ d^0_k+w,\ d^0_k+qw-\sum_{j=1}^q(\gamma_{r-1}-\gamma_{r-j})\right).
\end{equation}
Use this test only for $r\ge3$ and when the second and third entries of
the maximum are both nonpositive at $k=2$. Set $\cD_0=\cD_1=0$, $\cD_r=T$.
The term $d_k^0+w$ allows for the increase in $c_i$. The last term
in the maximum equals
$T-\sum_{j=1}^q(\gamma_{r-1}-w-\alpha_j)$ and ensures convexity at
the upper endpoint. Indeed the two candidate increments are
$\gamma_k-\alpha_{r-k}$ and $\gamma_{r-1}-w-\alpha_{r-k}$.
Both increments are nondecreasing. The two candidates coincide
at $k=r-1$ and the third entry extends
convexly to $T$ at $r$. For $r\ge4$, this gives convexity at $r-1$
if $\cD_{r-1}>0$, since $\cD_{r-2}$ is at least the third entry at
$r-2$. If $\cD_{r-1}=0$, convexity there follows from nonnegativity.
At the other end $\cD_2=0$ by assumption. For $r=3$ the list is
$0,0,0,T$. Thus $\cD(B)=\cD_k$ is nondecreasing and supermodular.
The extra $w$ covers every interior pivot in
\eqref{eraw}. The initial edge uses its true cost and the last edge needs
no additional pivot cost. It suffices to check $\cD_k\le\cP_k(U_B)$ for
$2\le k<r$ and $U_B<q$, using the preceding lower bound on $U_B$.

\section{All gaps at least 500}\label{large}
Throughout this section $r\ge500$. For $1\le k<r$ write
$\rho=q/r$, $b=k/r=1-\rho$, $w=0.15$ and $\theta=0.6$. We first record
\begin{align}
 \log(\lambda/r)&\le \frac{1}{2r}-\frac{t_*-t}{r},\qquad
 0\le \lambda-t\le \tfrac12\log r+1.6<0.0095r,\label{scale}\\
 D_q&\le t-\log\binom{r-1}q
 \le t+r(\rho\log\rho+b\log b)+\log((r+1)/b).\label{bin}
\end{align}
Indeed $r\log\lambda\le t+\log(r!)$ and
$\psi(r+1)\le\log r+1/(2r)$ by the trapezoid bound on the integral of
$1/x$ from $r$ to an integer tending to infinity. Thus $\lambda<r+1$.
For $n_0=\min(r,\lfloor\lambda\rfloor)$,
$t=n_0\log\lambda-\log(n_0!)$. Comparing its defining sum to the integral
of $(\log(\lambda/x))_+$ gives $t\le\lambda$.
The Stirling upper bound with remainder $1/(12n_0)$ \cite{Robbins} and
$\lambda-n_0-n_0\log(\lambda/n_0)\le1/(2n_0)$ give the other direction.
For \eqref{bin}, retain the first $k-1$ and the last of the nonnegative
summands in $t=\sum_j(\gamma_j-\log j)$. The binomial law of parameters
$r,q/r$ has a maximal atom at $q$ of size at least $1/(r+1)$, and
$\binom{r-1}q=b\binom rq$.

\subsection{Low internal entropy}
Suppose $t\le\theta r$. Then $\lambda/r<0.61$. At $q_0=\lfloor r/2\rfloor$,
\eqref{bin} gives $D_{q_0}+wq_0<0$, using $q_0/r\ge0.499$ and
$\log(2(r+1))/r<0.014$. Also $\log((r-1)/\lambda)>w$.
Take $c_i=\min(e_i+w,\ell_i)$ and
\[
 M_q=\min(T,R_q-wq)\ \ (0\le q\le q_0),\qquad M_q=T\ \ (q>q_0).
\]
Since $R_q$ is concave and $R_{q_0}-wq_0>T$, this list is nondecreasing
and concave. Moreover $R_q\ge T+w$ for $q_0\le q\le r-2$ by concavity and
$R_{r-2}-T=\alpha_{r-1}-\gamma_1>w$. We have $R_{r-1}=T$.
Thus $\cD(B)=T-M_q$ gives sufficient prices in
\eqref{vraw}--\eqref{eraw}, using the exact first-edge cost and the
last-edge clause of Lemma~\ref{prices}.

A failure of \eqref{budget} must have $q<q_0$, $z=U_B/q<1$ and
\begin{equation}\label{lowbad}
 0<D_q+wq+q(z+\log(1-z)),
\end{equation}
since $e_B\le U_B$. By \eqref{firstmean}, concavity of $\varphi$, and the
price inequality for $w=0.15$,
\[
 t\le q+k\varphi(U_B/k)+wU_B,\quad
 t/r\le Y:=\min\{\theta,\rho[1+z(\log(1+b/(\rho z))+w)]\},
\]
using continuity at $z=0$. If $\rho\ge1/64$, \eqref{bin} and
\eqref{lowbad} require
\begin{equation}\label{lowcheck}
 Y+\rho\log\rho+b\log b+w\rho+\rho(z+\log(1-z))>-0.014 .
\end{equation}
The rational check in Section~\ref{computations} excludes this.
For $\rho<1/64$, divide \eqref{lowbad} by $q$ and use the first inequality
of \eqref{bin}, $\binom{r-1}q\ge((r-1)/q)^q$,
$1+b/(\rho z)\le1/(\rho z)$ and $-z\log z\le1-z$ for $z>0$.
The resulting bound extends to $z=0$ by continuity. The right side
after division is at most
\[
 2+2w+(1-z)\log\rho+\log(1-z)-\log(1-1/r)
 \le1+2w-\log\log64-\log(1-1/r)<0,
\]
by maximizing $u\log\rho+\log u$ over $u>0$.

\subsection{High internal entropy}
Suppose $t>\theta r$. Use the unadjusted rank prices and suppose
\eqref{rawtest} fails. We must have $k\ge2$,
$a=\mu_B/k\in(0,1]$ and $y=1-ba\ge t/r>\theta$ by \eqref{firstmean}.
Set
\[
 P(b,x)=-\frac{1-b}{b}\log(1-bx/(1-b))-\log(1+x).
\]
This is increasing in $x$ and $b$ where $0\le x<(1-b)/b$, by
\eqref{penalty} and the power series for the first term. Thus
\begin{equation}\label{highbad}
 (D_q-k\delta)/k>P(b,e^{f(a)}-1)\ge f(a)^2/2,
\end{equation}
using $U_B/k\ge e^{f(a)}-1$ and $e^f-1-f\ge f^2/2$ for $f\ge0$.

For $b\ge0.07$ define
\[
 R(z,\rho)=\int_0^b(\log\max(z,x)-\log(\rho+x))\,\rd x,
 \qquad J(b)=1+\frac{1-b}{b}\log(1-b).
\]
Then $R(z,\rho)/b=J(b)+\log z+\cE(z/b)$, where
$\cE(u)=u-1-\log u$ for $0<u<1$ and zero otherwise.
Comparison of the sum in \eqref{Dz} with integrals gives
\[
 D_q\le r R(\lambda/r,\rho)+(\log(r/\lambda))_+ .
\]
For the numerator sum integrate the increasing function $\log\max(\lambda,x)$
on $[1,k]$. For the denominator sum use the integral of $\log x$ on $[q,r]$
minus $\log r$. The interval $[0,1]$ omitted in the numerator contributes
$\log\lambda$, giving the stated error. Since $D_q>0$ we have $\lambda>q$
directly from \eqref{Dz}, and $\lambda/r>\theta$. Thus the error is at
most $b/\theta$. Monotonicity of $R$ in $z$, \eqref{scale} and the
decreasing correction $\cE$ now give
\begin{equation}\label{highcheck}
 D_q/k\le J(b)+\log(y+0.0095)+\cE(y/b)+0.0034 .
\end{equation}
For $0.07\le b\le0.9$, $0.001\le a\le1$ in the admissible domain the
rational check in Section~\ref{computations} bounds the right side
strictly below $P(b,e^{f(a)}-1)$, contradicting \eqref{highbad}.
For $b\ge0.9$, we have $a<(1-\theta)/b\le4/9$, which forces
$e^{f(a)}-1>1/9$, outside the domain. For $b\ge0.07$ the same exclusion
applies to $a\le0.001$, since then $e^{f(a)}-1>99$.

\subsection{Short complements in the high regime}
Let $0<b<0.07$, $k\ge2$. Here $\lambda/r>\theta>b$, so the numerator
terms in \eqref{Dz} use $\log\lambda$. We get
\begin{equation}\label{shortineq}
 \frac{D_q-k\delta}{k}
 \le (1-1/k)\big[J(b)+\min(0,\log(\lambda/r))\big].
\end{equation}
Indeed, for any convex function on $[0,1]$ the average at $j/k$ for
$1\le j<k$ is at most its integral. To see this, choose $U$ uniformly
on $[0,1]$ and, given $U$, let $N$ have the binomial law with parameters
$k-2$ and $U$. Beta integration gives $\Prob(N=j-1)=1/(k-1)$ and
$\E(U\mid N=j-1)=j/k$. Apply conditional Jensen to $-\log(1-bU)$,
whose expectation is $J(b)$.

The series $J(b)=\sum_{j\ge1} b^j/(j(j+1))$ gives
$J(b)/b\le1/2+b/(6(1-b))$. Equations \eqref{highbad} and \eqref{shortineq}
give $a>1/2$ for $2\le k\le4$, using $b\le4/500$, and $a>1/5$ for
$k\ge5$, using $b<0.07$. Thus $h_0=ka=\mu_B$ satisfies
$1\le h_0<0.07r$.

\begin{lemma}\label{loss}
Under these conditions
\[
 t_*-t\ge C h_0,\qquad C=0.88\ \text{if }2\le k\le4,\qquad
 C=0.77\ \text{if }k\ge5.
\]
\end{lemma}
\begin{proof}
Choose $B_0$ with $H(B_0)=h_0$. By Lemma~\ref{scalarcap} there is a
cutoff $b'$ with $t=t(b')$ and $H(b')\ge\mu_D\ge h_0$. Thus $b'\le B_0$
and $t\le t(B_0)$. Write $F_0=H_r(B_0)$. In the convolution representation
of Lemma~\ref{scalarcap}, couple $V_{B_0}\le V$ by quantiles and let
$X=V+E$, $Y=V_{B_0}+E$.
We have
\[
 \E V_{B_0}=r-h_0,\qquad
 \E V_{B_0}^2=(r+1)(r-h_0)-B_0h_0
\]
by integration by parts. Hence $\E(X-Y)=h_0$ and
$\E(X^2-Y^2)=(r+3+B_0)h_0$. Integrate
$\Prob(Y\le z)-\Prob(X\le z)\ge0$ against $1/z,1,z$. Cauchy--Schwarz
gives $\E\log(X/Y)\ge2h_0/(r+3+B_0)$. The ratio of the capped to
uncapped density is at most $1/F_0$, so
\begin{equation}\label{couple}
 t_*-t\ge r\E\log(X/Y)+\log F_0
 \ge 2rh_0/(r+3+B_0)+\log F_0 .
\end{equation}
Chebyshev's inequality gives $H_r(1.13r)>1/2$. By the lower Stirling
bound on $r!$,
$H(1.13r)\le\sqrt{2r}\exp[-r(0.13-\log(1.13))]<1$ for $r\ge500$.
Since $H(B_0)=h_0\ge1$ and $H$ decreases, $B_0<1.13r$.

Along $0<H(B)\le h_0$, we have $B\ge r-H(B)\ge0.93r$ and
\[
 \frac{\rd(-\log H_r(B))}{\rd H(B)}
 =\frac{1}{B+H(B)-r}=\frac1{\E(B-V_B)} .
\]
Restrict $B-V_B$ to $[0,28]$. Its density there is proportional to
$(B-z)^{r-1}e^z$ and has logarithmic derivative at least $-0.145$ since
$B-28\ge0.874r$. Its ratio to a rate-$0.145$ exponential density is
increasing, so the restricted mean is at least
$1/0.145-28/(e^{4.06}-1)>6.4$. The unrestricted mean is still larger.
Integration gives $-\log F_0\le h_0/6.4$.

For $h_0\le4$, the upper Stirling bound and
$\log(1+u)\ge u-u^2/2$ for $u\ge0$ give
\[
 H(r+\sqrt r)\ge\sqrt{r/(2\pi)}\exp(-1/2-1/(12r))>4 .
\]
Thus $B>r+\sqrt r$ throughout this integration, and $-\log F_0\le h_0/22$.
Substitution in \eqref{couple} proves the lemma.
\end{proof}

From \eqref{scale}, \eqref{highbad}, \eqref{shortineq} and
Lemma~\ref{loss} we conclude
\begin{equation}\label{lastcheck}
 \frac{f(a)^2}{2}
 < (1-1/k)b\left(\frac12+\frac b{6(1-b)}+\frac1{2k}-C a\right).
\end{equation}
For $l\le k\le u$, replace $b$ by $\min(0.07,u/500)$,
$1-1/k$ by $1-1/u$ and $1/(2k)$ by $1/(2l)$, since the parenthesis must
be positive. For $u=\infty$ take $1/u=0$. The rational check in
Section~\ref{computations} excludes even this weaker inequality.

\section{Prices for individual subsets}\label{sets}
For the finite range we first apply the two scalar tests of
Section~\ref{payments}, subdividing the parameter $b$ in \eqref{band}.
If the tests fail to settle an interval, the difficulty is that sets
$B$ of the same size can have quite different values of $\mu_B$. We
shall allow the price to depend on this sum as well as on $|B|$.
Throughout this section $b$ denotes the cap parameter in \eqref{band}.

One additional test keeps the actual $\alpha_j$ and the credit $d_B$ in
\eqref{rawtest}. Write $H_s$ for the bound on $\nu_D$ supplied by
Lemma~\ref{scalarcap} at entropy $s$. We have
\begin{equation}\label{dcredit}
 d_B\ge k f_r(\min(1,H_s/k)).
\end{equation}
We also use the weaker version with $f$ in place of $f_r$. When $s=t$
the rank test always succeeds since $d^0_k\le0$, by comparing the first
$k-1$ and the last $k-1$ entries of the common list after cancelling
$\gamma_r=\alpha_r$. We can therefore restrict attention to $s<t$.

\subsection{The candidate set function}
The following test is used only when $L_t\le\log r$, so $\delta=0$.
Write $\eta=(r-1)/r$ and $c_i=e_i+w_i$. We use three choices for $w_i$.
\begin{enumerate}
\item $w_i=0$.
\item $w_i=\min\{\ell_i-e_i,\,0.31\eta(1-\mu_i)\}$.
\item With $(w,v)$ from \eqref{caps}, use
$w_i=\min\{\ell_i-e_i,\,0.31\eta(1-\mu_i),\,\eta w\}$.
\end{enumerate}
In every case $0\le w_i$ and $c_i\le\ell_i$. For the three choices we have,
respectively, $x_i\ge X(\mu_i)$ with
\begin{equation}\label{X}
 X(a)=
 \begin{cases}
 e^{f_r(a)}-1,\\
 \max\{e^{f_r(a)}-1,X_0(a)\},\\
 \max\{e^{f_r(a)}-1,X_v(a)\}.
 \end{cases}
\end{equation}
Indeed $e_i+0.31\eta p_i\ge h(p_i)$ by \eqref{phiineq} and
Lemma~\ref{letters}. Also
$e_i+\eta w\ge \eta(f(\mu_i)+w)+(1-\eta)h(p_i)$, which is at least the
smaller of $f(\mu_i)+w$ and $h(p_i)$. Apply \eqref{caps}.
Every function $X$ in \eqref{X} is decreasing and convex.
At zero we use its limiting value $+\infty$.

Take two lists $G_k',b_k'$ with $G_0'=G_r'=b_0'=b_r'=0$, $b_k'\ge0$.
For $|B|=k$, write $z=\mu_B$ and define
\begin{equation}\label{setprice}
 g(B)=d_k^0+G_k'-b_k' z,\qquad
 \cD(B)=\max_{C\subseteq B} g(C).
\end{equation}
We require $g$ to be supermodular and $g(B)\le T$. Then $\cD$ is
nondecreasing and supermodular, with the correct endpoints. For
supermodularity take maximizing subsets inside two sets and use their
union and intersection. By monotonicity of the budget after
Lemma~\ref{prices}, it suffices to check
\begin{equation}\label{upper}
 g(B)\le\cP_k(U_B)+k f_r(\min(1,H_s/k))
\end{equation}
for nonempty proper $B$ with $U_B<q$. The empty subset has value zero.

\subsection{Lower bounds required of the prices}
Choose a number $J_q\le0$ such that
$\cL_q(s,\nu_A)\le\sum_{j=1}^q\alpha_j+J_q$ for all prefixes of size $q$.
It is enough to use $J_q=0$, or one may take any upper bound on
$\cL_q(s,0)-\sum_{j=1}^q\alpha_j$ capped at zero. By
\eqref{proj}, \eqref{vload} and \eqref{eload}, a sufficient pair of
inequalities for a nonempty proper $B$ and $i\in B$ is
\begin{align}
 y_B&\ge\cL_k(t,z)+J_q-A_k^*,\label{vertex}\\
 y_B&\ge\cL_{k-1}(t,z-\mu_i)+J_q+\log r-A_k^*+w_i.\label{edge}
\end{align}
For example, after subtracting the log load bound using $c_i$,
the log edge capacity is at least
$y_B+A_k^*-\log r-\cL_{k-1}(t,z-\mu_i)-J_q-w_i$.
The right sides need only be bounded by $\max(0,g(B))$.
For $k=1$ the vertex follows from \eqref{vraw} and $R_{r-1}=T$.
The last edge follows from \eqref{eraw} and the last-edge bound.
The first edge follows from $c_i\le\ell_i$.

There is an alternative for \eqref{edge}. Since
$(y_i-\beta_i)_+-e_i\le y_i$ by nonnegativity of $y_i,d_i,e_i$,
it suffices that
\begin{equation}\label{head}
 y_{B-i}\ge \cL_{k-1}(t,z-\mu_i)+\log r-A_k^* .
\end{equation}
For an integer $0\le h_1\le r-2$ a certificate may use this for
$2\le k\le h_1+1$. Then on every set of size $1\le k\le h_1$ we require
the stronger vertex inequality with right side
$\cL_k(t,z)+\log r-A_k^*-\alpha_q$.
This also covers \eqref{vertex} as $\alpha_q\le\log r$ and $J_q\le0$.

\subsection{Low-dimensional checks}\label{poly}
All conditions on the lists in \eqref{setprice} can be verified without
iterating over subsets of $D$. Suppose the parameters have been restricted to
\[
 t_-\le t\le t_+,\quad s_-\le s\le s_+,\quad
 m_-\le\max_i\mu_i\le m_+,\qquad H_-\le\mu_D\le H_+ .
\]
We use $H_+\ge H(b)$ at the lower end of the cap interval and may take
$H_-=m_-$. Refinements can intersect these bounds with further bounds on
$\mu_D$. For each $k$ use
\[
 \max(0,H_--q m_+)\le z\le\min(km_+,H_+).
\]
Here and in the computations, upper bounds on $d^0_k$ use $t_+,s_-$.

\paragraph{Endpoints and curvature.}
We have $g(\varnothing)=0$ and $g(D)=T$. For $1\le k<r$, the condition
$g(B)\le T$ is equivalent to $G_k'-b_k'z\le R_q$ by \eqref{R}.
Given $l\le L_t$ and $u\ge L_s$, a lower bound for $R_q$ is
\begin{equation}\label{end}
 \max\left\{0,\sum_{j=1}^q
       (\max(l,u,\log(r-j))-\max(u,\log j))\right\}.
\end{equation}
Indeed minimize first with $L_t=\max(l,L_s)$. Up to $L_s=l$ the
difference is nonincreasing. Above that value, order the numerator indices
as $r-q,\ldots,r-1$ and compare them termwise with $1,\ldots,q$.
Each difference is nonnegative and nonincreasing as the common floor rises.

For $0\le k\le r-2$ let $v_0$ denote the sum of the means of two added letters.
Supermodularity is equivalent to the nonnegativity of all elementary
mixed differences. In \eqref{setprice} the difference is
\begin{equation}\label{mixed}
 \kappa_k+G_k'+G_{k+2}'-2G_{k+1}'
  +b_{k+1}'(2z+v_0)-b_k'z-b_{k+2}'(z+v_0),
\end{equation}
where $\kappa_0=\gamma_1-\gamma_r+\alpha_r-\alpha_{r-1}$ and
$\kappa_k=\gamma_{k+1}-\gamma_k+\alpha_{r-k}-\alpha_{r-k-1}$ for $k\ge1$.
For the increments of each list take the highest possible floor.
For $\gamma_1-\gamma_r$ use the lowest. The remaining expression is affine
on the polygon
\[
 0\le z\le km_+,\quad 0\le v_0\le2m_+,\quad
 \max(0,H_--(q-2)m_+)\le z+v_0\le H_+ .
\]
Testing its vertices suffices.

\paragraph{Projection bounds.}
For each length $l$ use the zero line and a finite choice of lines
$C-a z$ bounding $\cL_l(t,z)-\sum_{j\le l}\gamma_j$ above.
A tilt $m\ge l>0$ gives $a=1-G_l/G_m$ and one can take
\[
 C=\max_{t'\in\{t_-,t_+\}}
 \left\{l(\log G_m+t'/m)-\sum_{j=1}^l\max(L_{t'},\log j)\right\}
\]
by concavity in \eqref{water}. The same construction with $s$ gives
$J_q$ using the minimum of the intercepts, including zero.
For \eqref{vertex} subtract $d_k^0$ from the demand and add
$\gamma_k-\gamma_r+J_q$ to the lines of length $k$. With \eqref{head}
in force for sets of size $k+1$, use $\gamma_k-\alpha_q$ instead.

For \eqref{edge} subtract $d_k^0$ and use the lines of length $k-1$.
The resulting additional intercept is at most
\[
 J_q+\omega+\max(a-\omega,0)m_+,
\]
because $a\mu_i+w_i\le\omega+(a-\omega)\mu_i$ with $\omega=0$ in
the first prescription and $0.31\eta$ otherwise. For a finite cap one
may also use $J_q+a m_++\eta w$. Using the zero tilt we can also use
$J_q+0.31(k-z)$ since $1-\mu_i\le k-z$.
Given the resulting upper lines $C_j-a_jz$, failure of the sufficient
bound requires \emph{all} inequalities
\[
 d^0_k+C_j-a_j z>0,\qquad C_j-a_j z>G_k'-b_k'z
\]
simultaneously. We exclude their intersection with the allowed interval
for $z$ by rational arithmetic.

\paragraph{The upper budget.}
Distinguish a letter attaining the largest mean. If it is outside $B$ we
have $z\le H_+-m_-$. Otherwise $z\ge m_-$ and one letter in $B$ has mean
at least $m_-$. Write $a_0=0$ in the first case and $a_0=m_-$ in the
second. Jensen and \eqref{X} give
\begin{equation}\label{Umin}
 U_B\ \ge\
 \begin{cases}
 kX(z/k),&z\ge k a_0,\\
 X(a_0)+(k-1)X((z-a_0)/(k-1)),&z<k a_0.
 \end{cases}
\end{equation}
In the second line the sum is minimized at the smallest allowed
distinguished mean, by convexity. For $k=1$ use the first line.
Since the bound decreases with $z$, one test of \eqref{upper} divides
the interval into equal parts, using the left endpoint for $g(B)$ and
the right endpoint for \eqref{Umin}. Endpoints may be rounded down to
the computational grid when shared between consecutive parts.

The other test builds affine lower bounds on $\cP_k(U_B)$.
If $X(u)\ge a_1-b_1u$ then $U_B\ge ka_1-b_1z$. Choose a letter in
$B$ of mean at least $a_0$. When $a_0=0$ any letter in $B$ will do.
Using a second bound $X(u)\ge a_2-b_2u$ for this letter gives
\[
 U_B\ge(k-1)a_1+a_2-b_1z+\min_{a_0\le u\le1}(b_1-b_2)u.
\]
At any $0<U_0<q$ the tangent to $\cP_k$ has nonnegative slope, so we
can substitute either lower bound into this tangent. Include also the
zero line. As before, subtract the credit in \eqref{upper} from $g(B)$.
The test fails only if the resulting value exceeds every lower line
at the same $z$. We exclude this by intersecting the strict inequalities.

It remains to obtain affine lower bounds on $X$. For $e^{f(u)}-1$
use its usual tangent at any $a>0$. For $X_v$ the tangent upper bound
on $\varphi(x)+vx$ at $b'>0$ implies
\[
 X_v(u)\ge
 \frac{1/(1+b')-u}{\log(1+1/b')-1/(1+b')+v}.
\]
For the averaged term, let $d=1/((1+b')\log(1+1/b')-1)$.
A supporting line for $h(1-u)$ is
$\log(1+b')+d(1-\varphi(b')-u)$.
Combine it with the tangent to $f$ at $a$ in the proportions of $f_r$.
If the resulting affine function is $L$, then
$\exp(L(a))(1+L(u)-L(a))-1$ is a lower bound for $e^{f_r(u)}-1$.
The inequalities hold for every choice of the trial points.

\section{Finite verification}\label{computations}
Only the inequalities in the following lemma require computation. The
number of real parameters to be considered is bounded independently of
$n$ and $|\cS|$. In particular, we do not enumerate families of sets.

\begin{lemma}\label{computelemma}
The inequalities \eqref{caps} hold. For $r\ge500$ the necessary inequalities
\eqref{lowcheck}, \eqref{highbad} with \eqref{highcheck}, and \eqref{lastcheck}
are excluded on the ranges specified in Section~\ref{large}.
For each integer $2\le r<500$ the scalar tests of Section~\ref{payments},
the refined rank test \eqref{rawtest}, and the set tests of
Section~\ref{sets}, taken together, cover all admissible data.
\end{lemma}

\begin{proof}
For \eqref{caps}, bisect $[0,1]$ in $a$. On a closed interval with endpoints
$l,u$ evaluate $\varphi(x)+vx$ at $x=\exp(u-1+w)/u-1$ and compare with
$1-l$. This is sufficient since $f$ decreases. The five columns require
$170,180,172,135,144$ accepted intervals, respectively.

\paragraph{Rational calculations for the large gaps.}
To enclose
$\log x$ reduce by powers of two to $1\le x\le2$, and use
$2\sum_{j=0}^{12}z^{2j+1}/(2j+1)$ for $z=(x-1)/(x+1)$ with remainder
between zero and $2z^{27}/(27(1-z^2))$. For $e^{a-1}$ the Taylor
polynomial of degree fifteen at zero in $a-1\le0$ is a lower bound.

In \eqref{lowcheck} bisect the longer side in the rectangle
$[1/64,1/2]\times[0,1]$ of $\rho,z$. For an upper bound on $Y$, take the
larger $\rho$ in the outside factor, the smaller $\rho$ in the logarithm,
and the larger $z$ in $z(\log(1+b/(\rho z))+w)$, which increases in $z$.
Use the smaller $\rho$ in the decreasing entropy sum, the larger for
$w\rho$, and the smaller $\rho,z$ for the final nonpositive term.

For \eqref{highcheck} use the rectangle $0.07\le b\le0.9$,
$0.001\le a\le1$ with initial breaks at $0.2,0.6$ in $b$.
Discard boxes with $1-ba<\theta$ throughout or where
$e^{f(a)}-1\ge(1-b)/b$ throughout. Upper bounds use increasing $J$,
the largest $y=1-ba$ in the logarithm and the smallest possible $y/b$
in the decreasing correction, retaining $y\ge\theta$.
Use the smallest $b$ and largest $a$ for a lower bound on
$P(b,e^{f(a)}-1)$. For \eqref{lastcheck} bisect in $a$ with the
enlargements already described and use the smallest $a$ on the right and
the largest on the left. The ranges of $k$ are
\[
 [2,2],\ [3,4],\ [5,8],\ [9,14],\ [15,21],\ [22,28],\ [29,\infty).
\]
The three checks terminate with $4\,185$ low rectangles, $1\,875$ high
rectangles and $58$ short intervals, counting domain exclusions.
The same programs check the elementary numerical constants in these tests.

\paragraph{Finite-gap subdivision.}
We store interval endpoints and coefficients as integers in units
of $1/S$, where $S=10^{11}$. Arb
\cite{Arb} encloses elementary and special functions at 128-bit working
precision. Bounds are rounded outwards. For finite $X_v(a)$ a proposed
positive lower endpoint $x$ is accepted only after checking
$x(\log(1+1/x)+v)<1-a$ by ball arithmetic. Trial points for the supporting
lines are arbitrary and their coefficients are enclosed afresh. Floating-point approximations are used only to choose trial
points and subdivisions. For instance, for $r\le24$ we also try
$m=j/8$ with $l<m\le r+1$ in the projection bounds of
Section~\ref{poly}. Lemma~\ref{projection} permits nonintegral $m$.

For each $r$ start with $[0,B_*]$ and $[B_*,\infty]$ in the cap parameter,
where $B_*=r+8\lfloor\sqrt r\rfloor+20$. Use \eqref{series} with its
tail estimates at the endpoints, and $t_*$ at infinity.
Write $t_-,t_+$ for the resulting bounds on $t$. Use $L_{t_+}$
as an upper bound on $L_t$ and evaluate $H$ at the lower endpoint
of the cap interval to bound $\mu_D$ from above. Replace $\alpha_j$
by $\log j$ in upper bounds for $d_k^0$.
Test \eqref{rawtest} as weakened in \eqref{Dz}, then \eqref{repair}
for the two stated $w$ when eligible. For the latter the loss
$\sum_{j=1}^q(\gamma_{r-1}-\gamma_{r-j})$ is minimized at the highest
possible $L_t$ since $\gamma_{r-1}=\log(r-1)$. In both tests a lower
bound $U_B\ge q$ dispenses with the budget check for that $k$.
The unbounded interval passes directly. Otherwise bisect failed intervals,
passing them to the next stage when the width in $t$ is below $1/50$
for $r<150$ or $1/500$ otherwise. Adjacent residual intervals are merged.
There are no residual intervals at $r=2$ or for $132\le r\le499$.

\paragraph{Residual intervals.}
For each remaining $r$ we use one binary tree for each merged interval.
A node represents a box of admissible parameter bounds. Initially $0\le s\le t_+$ and
$0\le\max_i\mu_i\le1$. An internal node bisects the interval of the cap
parameter, $s$, the largest mean, or the total mean, as indicated by its
tag. Both children contain the shared rounded midpoint. At every node
intersect the upper bound on $s$ with $t_+$, use \eqref{band} for the
total mean, and use the lower bound on the largest mean as a lower
bound on the total. For $H_s$ in \eqref{dcredit}, any $b'$ with
$t(b')\le s_-$ gives an upper bound $H(b')$. The checker starts with
$b'=0$ and improves this bound by bisection. Each leaf certifies
one of the following statements.
\begin{enumerate}
\item The box is impossible or $s\ge t$, or the scalar tests now pass.
\item The unadjusted rank test passes with the refined bounds in
\eqref{rawtest}, \eqref{dcredit} and, when needed, \eqref{Umin}.
\item Two integer lists in units $1/S$ specify \eqref{setprice}. The
checker verifies the endpoints, signs, all mixed differences
\eqref{mixed}, every required projection bound and \eqref{upper}.
The certificate specifies which of the three choices of $w_i$ to
use, the range for \eqref{head} and the number of intervals or
tangents for the budget test.
\end{enumerate}
The affine tests treat $z$ as a real variable. In particular, testing for
a simultaneous violation amounts to intersecting strict half-lines. We
compare endpoints by cross multiplication and check a singleton separately. The polygon test evaluates the two
extreme $z$ values at each breakpoint of the range of $z$ as a function
of $v_0$. These steps verify closed boxes, including boundaries.

\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Accepted finite-gap tests & Count\\
\midrule
Initial scalar intervals & $35\,871$\\
Refined rank tests & $7\,535$\\
Set-dependent certificates & $47\,930$\\
\bottomrule
\end{tabular}
\end{center}
All leaves pass one of the tests. Since the two children of each
internal node cover the parent box, this proves the required inequalities
on every remaining interval.
\end{proof}

\begin{proof}[Conclusion of the proof]
For each $r\ge2$ the estimates of Section~\ref{large} or the finite-gap
part of Lemma~\ref{computelemma} supply a nondecreasing supermodular
$\cD$ with the endpoints and budget of Lemma~\ref{prices}. By
\eqref{vraw}--\eqref{eraw} or \eqref{vertex}--\eqref{head}, the logarithm
of each normalized load is at most the corresponding log capacity.
Multiplying the path probabilities by $\tau$ proves Proposition~\ref{interval}.
For $r=1$ the only edge has capacity one and both endpoints have capacity
at least $\tau$. The two assignments of Section~\ref{intro} and the integral
decomposition now prove Theorem~\ref{main}.
\end{proof}

\paragraph{Formal proof.}
The formalization in Lean~4 \cite{Lean} with mathlib \cite{Mathlib}
proves Proposition~\ref{interval} and deduces Theorem~\ref{main} from it. The formal statement of the proposition multiplies the flow
and all capacities by $r$. The proof works directly with cuts. It uses
finite approximations for the two assignments in Section~\ref{intro}
and bounds the change in cut costs under transpositions, without
constructing the Poisson process of Lemma~\ref{clock}.

The estimates also differ. Lean uses the full-set bound
\eqref{fulltilt} in place of the capped densities of
Lemma~\ref{scalarcap}. It treats $r\le3$ separately, checks its own
price inequalities for $4\le r\le18$ and uses a split at $t=0.52r$ for
$r\ge19$, with uniform estimates from $r=60$ onwards. Lean does not
formalize the continuous entropy construction of Section~\ref{entropy},
the capped-density estimates of Lemmas~\ref{scalarcap} and~\ref{loss},
or the numerical verification in Lemma~\ref{computelemma}. The latter
uses the separate programs and certificates supplied with the paper.

\paragraph{Use of AI tools.}
The research, the programs and a draft of this paper were developed
with the assistance of AI models. The main AI contributions to the proof
came from GPT-6.3 Astra. The author is responsible for the content.

\clearpage
\pdfbookmark[1]{References}{references}


\begin{thebibliography}{99}
\fontsize{10.3}{12.9}\selectfont
\setlength{\itemsep}{2pt}
\setlength{\parskip}{0pt}
\bibitem{CS}
D.~Chakrabarty and C.~Seshadhri,
\href{https://doi.org/10.4230/LIPIcs.ITCS.2025.34}{Directed hypercube routing,
a generalized Lehman--Ron theorem, and monotonicity testing},
ITCS 2025, LIPIcs \textbf{325} (2025), Art.~34.
See also \href{https://arxiv.org/abs/2409.02206v2}{arXiv:2409.02206v2}.
\bibitem{Lean}
L.~de Moura and S.~Ullrich,
\href{https://lean-lang.org/papers/lean4.pdf}{The Lean 4 theorem prover and programming language},
in \emph{Automated Deduction -- CADE 28}, Lecture Notes in Comput. Sci.
\textbf{12699}, Springer, 2021, 625--635.
\bibitem{Edmonds}
J.~Edmonds, Submodular functions, matroids, and certain polyhedra,
in \emph{Combinatorial Structures and Their Applications}, Gordon and Breach,
New York, 1970, 69--87.
\href{https://doi.org/10.1007/3-540-36478-1_2}{Reprinted} in
Lecture Notes in Comput. Sci. \textbf{2570} (2003), 11--26.
\bibitem{FF}
L.~R. Ford, Jr. and D.~R. Fulkerson,
\href{https://doi.org/10.4153/CJM-1956-045-5}{Maximal flow through a network},
Canad. J. Math. \textbf{8} (1956), 399--404.
\bibitem{Hall}
P.~Hall, \href{https://doi.org/10.1112/jlms/s1-10.37.26}{On representatives of subsets},
J. London Math. Soc. \textbf{10} (1935), 26--30.
\bibitem{HL}
A.~Henriksson,
\href{https://zenodo.org/records/25074862/files/Boolean-cube-routing.pdf}{Packing directed paths between layers of the Boolean cube},
preprint, \href{https://doi.org/10.5281/zenodo.25074862}{Zenodo 25074862} (2026).
\bibitem{HP}
A.~Henriksson,
\href{https://zenodo.org/records/25076053/files/Seven-dimensional-cube-routing.pdf}{Hypercube routing through dimension seven and on Cartesian products},
preprint, \href{https://doi.org/10.5281/zenodo.25076053}{Zenodo 25076053} (2026).
\bibitem{Arb}
F.~Johansson,
\href{https://arxiv.org/abs/1611.02831}{Arb: efficient arbitrary-precision midpoint-radius interval arithmetic},
IEEE Trans. Comput. \textbf{66} (2017), 1281--1292.
\bibitem{LR}
E.~Lehman and D.~Ron,
\href{https://doi.org/10.1006/jcta.2000.3148}{On disjoint chains of subsets},
J. Combin. Theory Ser.~A \textbf{94} (2001), 399--404.
\bibitem{Mathlib}
The mathlib Community,
\href{https://arxiv.org/abs/1910.09336}{The Lean mathematical library},
in \emph{Proceedings of the 9th ACM SIGPLAN International Conference on
Certified Programs and Proofs}, ACM, 2020, 367--381.
\bibitem{Ohlin}
J.~Ohlin,
\href{https://doi.org/10.1017/S0515036100008102}{On a class of measures of dispersion with application to optimal reinsurance},
ASTIN Bull. \textbf{5} (1969), 249--266.
\bibitem{Prekopa}
A.~Prékopa,
\href{https://acta.bibl.u-szeged.hu/14411/1/math_034_335-343.pdf}{On logarithmic concave measures and functions},
Acta Sci. Math. (Szeged) \textbf{34} (1973), 335--343.
\bibitem{Robbins}
H.~Robbins,
\href{https://doi.org/10.2307/2308012}{A remark on Stirling's formula},
Amer. Math. Monthly \textbf{62} (1955), 26--29.
\end{thebibliography}
\end{document}